\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\pdftrailerid{}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{Saving faces in integral covers of uniform hypergraphs}
\author{Matthew Teschke}
\date{January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
In Aharoni and Zerbib's generalization of Tuza's triangle problem,
how many $(r-1)$-faces suffice to cover every edge of a finite
$r$-uniform hypergraph $H$? If $\nu(H)$ is the largest number of edges
no two of which share a face, taking all their faces gives a cover of
size $r\nu(H)$. We prove that the minimum size satisfies
$\tau(H)\le (r-1/100)\nu(H)$ for every $r\ge4$.
At rank four the factor drops to $1673/429\approx3.900$ and at rank
five to ${5683}/{1169}\approx4.861$. Excluding the complete
$r$-graph on $r+1$ vertices improves these factors to
$4352/1131\approx3.848$ and ${5603}/{1153}\approx4.8595$,
respectively. We pack single edges alongside pairs that share a face
and use a Tur\'an density bound of Pikhurko, Yang and Zhu to find
faces we can omit simultaneously.
\end{abstract}

\section{The covering problem}
How many edges must we delete from a graph to destroy all its triangles?
If the largest packing of edge-disjoint triangles has size $\nu$, deleting
all $3\nu$ edges of the packing suffices, since any surviving triangle
would enlarge it. Tuza \cite{tuza} conjectured that $2\nu$ edges always
suffice. In 1999 Haxell \cite{haxell} broke the barrier of three,
bounding the minimum number $\tau$ of deletions by $(66/23)\nu$,
with $66/23\approx2.870$. Vuong's preprint \cite{vuong} gives $8/3$.

View the triangles as the edges of a $3$-uniform hypergraph and their
pairs of vertices as faces. In their 2020 article Aharoni and Zerbib
\cite[Theorem 2.1]{az} proved the $66/23$ bound for all $3$-graphs
and asked how far the saving extends to higher ranks.
Let $H$ be a finite simple $r$-uniform hypergraph with $d=r-1\ge3$.
A face is a $d$-set. Write $\nu=\nu^{(d)}(H)$ for the largest number
of edges no two of which share a face, and $\tau=\tau^{(d)}(H)$ for
the fewest faces we can choose so that each edge contains one.
Again all faces of a maximum packing give $\tau\le r\nu$.
Aharoni and Zerbib conjectured that
\[
  \tau^{(r-1)}(H)\le \ceil{(r+1)/2}\,\nu^{(r-1)}(H).
\]
The complete $r$-graph on $r+1$ vertices shows why this factor is
necessary. Any two edges share a face, so $\nu=1$, and each face
covers exactly two edges. Pairing the edges and covering any leftover
separately attains the lower bound.

\paragraph{What was known.}
For integral covers and packings, Parker \cite[Theorems 2 and 3]{parker}
proved the conjecture for $\nu\in\{2,3\}$. On random hosts Basit and
Galvin \cite[Theorems 1.5 and 1.7]{bg} obtained the conjectured bound
with high probability through rank five and a factor $Cr$ with $C<1$
in higher ranks. If each face belongs to at most $\Delta$ edges,
$\Delta\ge2$, Yu \cite[Theorem 1]{yu} gives the integral factor
$r-\ceil{(r-\Delta)/2}/\Delta$.

Basit et al.\ \cite{basit} and Wang \cite[Theorem 1]{wang} bounded the
fractional cover number in terms of the integral packing number,
with Wang attaining $(r+1)/2$. Chen \cite[Theorems 4.1 and 5.1]{chen}
improved the fractional bound for clique-free hosts and obtained
trade-offs for ordinary graphs. Guruswami and Sandeep \cite{gs}
relaxed the packing side.

In the literature we reviewed, the best
general factor for two integral optima on arbitrary finite hosts
with unrestricted packing number remained $r$ for $r\ge4$.

\begin{theorem}\label{main}
For every $r\ge4$ we have $\tau\le(r-1/100)\nu$.
Write $f=0$ in general and allow $f=1$ when $H$ has no complete
$r$-graph on $r+1$ vertices. Then $\tau\le F\nu$ with
\[
\begin{array}{c|cc}
 & f=0& f=1\\\hline
r=4&1673/429&4352/1131\\
r=5&5683/1169&5603/1153
\end{array}
\]
For $d\ge4$ one may take $F=r-1/(400d)$. For each fixed $\epsilon>0$
one can save $\Omega_\epsilon((\log d)^{-1-\epsilon})$ from $r$ as $d$ grows.
\end{theorem}

At rank four the two columns give approximately $3.900$ and $3.848$,
and at rank five they give $4.861$ and $4.8595$. The uniform saving
of $1/100$ is additive. The conjectured factor $\ceil{(r+1)/2}$
remains open.

\paragraph{How the saving arises.}
We replace a maximum packing by a weighted packing of single edges
and two-page books, each formed by two edges sharing a face.
Books are cheap to cover. When singles predominate, we instead
ask which faces we can omit together. Packing optimality leaves each edge
avoiding all book spines with at least two packed faces. Edges with
exactly two give the contact graph on faces (Sections~2--4). The Balanced Exchange argument in Sections~5--6
then connects the problem to hypergraph Tur\'an theory. We mark faces
with an $H_3^{(d)}$-free $d$-graph, that is, one meeting each $r$-set
in at most two faces. Only a pair of marks can create a conflict.
Controlling how often adjacent faces
are marked together lets us resolve these conflicts while retaining
an integral saving.

\paragraph{Three general bounds.}
Our strongest uniform bound uses the density estimate of
Pikhurko, Yang and Zhu \cite[Theorem 3.1]{pyz} in Section~8.
Two weaker bounds have independent proofs. Section~6 gives an
elementary saving of order $1/d$ for $d\ge4$, formalized in Lean~4.
Sections~9--10 give a self-contained logarithmic improvement by
recursively constructing the marked family and tracking adjacent pairs.

\section{Two ways to spend the packing budget}
We put a small premium on a pair of overlapping edges. It lets us
undo a pairing cheaply when a new edge needs room.

A \emph{single} is an edge. A \emph{book} has two pages $Sx,Sy$ with
common face $S$ (the spine) and distinct outside tips $x,y$.
Juxtaposition denotes union. The $2d$ other faces are gates.
An object owns every face of its edges. Require disjoint ownership
between objects and maximize
\[
 ws+(w+2)a,\qquad w=2r+1,
\]
where $s,a$ count singles and books. Keeping a page per book shows
$s+a\le\nu$. Trimming to the other page frees any specified gate
at cost two. The score optimum may differ from a maximum ordinary
packing. The first cover economizes on books. The second economizes
on singles, with variants A and B in Section~4.

\paragraph{A four-set example.}
Use digits for vertices. Start with pages $0123,0124$ and add $0134$.
It meets gates $013,014$ of the same book. One trim cannot free both.
Buying $012$ and $013$ covers all three edges. Now add $0135$.
It meets just the first gate of the original book. Trim and insert as shown.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(360,76)
\put(0,46){\framebox(62,20){$0123$}}
\put(0,4){\framebox(62,20){$0124$}}
\put(31,24){\line(0,1){22}}
\put(37,31){\makebox(30,10){$012$}}
\put(74,31){\vector(1,0){58}}
\put(72,40){\makebox(60,12){trim}}
\put(143,21){\framebox(62,20){$0124$}}
\put(216,31){\vector(1,0){66}}
\put(216,40){\makebox(66,12){insert}}
\put(294,46){\framebox(62,20){$0135$}}
\put(294,4){\framebox(62,20){$0124$}}
\put(0,67){\makebox(62,9){\small score 11}}
\put(294,67){\makebox(62,9){\small score 18}}
\end{picture}
\end{center}
The two new owners intersect only in $01$. This gain rules out the
original book alone as an optimum on the enlarged host.

For triangles, Wang \cite[Lemma 2.2]{graph} covers singles, spines
and the two possible crosses of a two-page book, assuming maximality
for every selection of one page per book. Shi \cite[pp.~4--5, 48]{shi}
optimizes singles and books with disjoint supports, pays to drop a
page and uses contacts and random priorities. Teschke gives a sequential
recovery argument and a priority test \cite[Lemma 2.2 and Section 6.2]{tk}
and treats long lists \cite[pp.~3--5]{ta}. Here trimming under our
rank-dependent score supplies the obstruction to insertion. We pair
the crosses formed by opposite gates and use a two-owner exchange to turn
density bounds into integral savings. Chen \cite[Section 3]{chen}
uses two owners in a different exchange involving private pages.

\begin{lemma}[Cheap books and contacts]
Put $b=1+\floor{(r-f)/2}$ and $D=2r-1$. Then $\tau\le rs+ba$.
Every edge avoiding spines contains at least two owned faces.
\end{lemma}
\begin{proof}
Buy all single faces and spines. Two gates of one page force that page.
Opposite gates fit together only in a cross $(S-i)xy$.
At most $d-f$ crosses are present, since all $d$ complete a clique.
Pair them arbitrarily and buy a common face per pair and one face
for any leftover. A missed edge now hits at most one gate per book.
Trim those books and insert the edge for gain at least $w-2r=1$.
For the second assertion, a free edge can be inserted. With just one
owned face we can extend its single to a book or trim its book and insert.
All three operations increase the score.
\end{proof}

\section{Which faces can disappear together?}
Start the second cover with all $rs+Da$ owned faces. Mark at most two
faces per edge and keep every spine. Only an edge avoiding spines with
exactly two owned faces can be lost. Call it a \emph{contact} joining
those faces. We must avoid omitting both ends.

A contact cannot join faces of the same single, which would force
the whole edge. Two gates from different books permit two trims and
insertion. Thus gate pairs lie in the matching given by present crosses.
A single face $t$ has contacts $tz$ with distinct tips outside its owner.
Call it high at degree at least $d+1$, low otherwise. The list of a high face consists of these distinct
external tips. Other high faces always exclude the joining face.

\begin{lemma}[Processing contacts]
After removing singles and optionally trimming books and inserting an edge,
we can earn at least two per contact incident to the removed singles,
provided the chosen contacts are pairwise face-disjoint and share no
face with the insertion.
\end{lemma}
\begin{proof}
Each has at most one remaining owned face and avoids spines.
The three operations in the preceding proof earn $w,2,w-2$.
New ownership and new spines occur only inside processed edges, so
the next operation remains possible even on a previously touched book.
\end{proof}

\begin{lemma}[Gate and two-owner exchanges]\label{exchange}
A face with two other high faces on its single cannot join a gate.
A contact cannot have all $d$ other faces high on one single and
two other high faces on the opposite single.
\end{lemma}
\begin{proof}
For a gate, remove the single, trim and insert the contact at net
cost two. Choose contacts on the two high faces with distinct tips
avoiding the joining tip. Distinct bases and distinct external tips
give face-disjoint edges, earning four.

For two owners write the contact and singles as
\[
 g=Cab,\qquad A=Cax,\qquad A'=Cby,\qquad |C|=d-1.
\]
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(300,42)
\put(0,10){\framebox(54,20){$Cax$}}
\put(54,20){\line(1,0){69}}
\put(123,10){\framebox(54,20){$Cab$}}
\put(177,20){\line(1,0){69}}
\put(246,10){\framebox(54,20){$Cby$}}
\put(54,23){\makebox(69,12){$Ca$}}
\put(177,23){\makebox(69,12){$Cb$}}
\end{picture}

\small The contact in the middle borrows one face from each owner.
\end{center}
The letters $a,b,x,y$ here denote vertices outside $C$ and are distinct by ownership and $g\ne A,A'$.
The remaining bases on $A$ are $Cx$ and $(C-i)ax$ for $i\in C$.
Each high list has at least $d-1$ tips outside both owners, losing
at most $b,y$. Choose distinct outside tips for all $d$ lists.
If the last list is stuck after greedy choices it equals the chosen set.
Move any earlier choice outside that set if possible and reuse its tip.
Otherwise all lists equal that set and both inside tips are available.
Use $y$ on one ordinary base $(C-i)ax$ and distinct outside tips elsewhere.

On $A'$ choose from two high lists using distinct tips outside both
owners. Take $Cy$ first if present, avoiding the tip on $Cx$.
Only $Cx,Cy$ share $d-1$
base points across sides. The exceptional edge $(C-i)axy$ meets the
opposite choices only in $(C-i)y$ or a subset. All choices meet $g$
in at most $d-1$ points. Remove both singles, insert $g$ and process
the choices for net gain at least $2(d+2)-w=1$.
\end{proof}

\section{From marks to a numerical saving}
We give the accounting once so that different random constructions
can use the same exchange lemmas. Assume a common mark probability
$p>0$, at most two marks per edge and joint probability at most $u$
on adjacent faces (intersection size $d-1$).
An isolated mark has no marked contact neighbor.
A priority choice wins if marked and earlier than all marked choices
joined to it in a common independent uniform order. Write $M$ for a
lower bound on the win probability for a low choice. With $q=u/p$,
\[
 M=\frac p{1+dq}
\]
is always available. Indeed the conditional expected number of marked
competitors is at most $dq$ and $1/(1+x)$ is convex.
Write $L_0$ for a lower bound on the sum of isolation probabilities
for three low choices.

\paragraph{Cover A.}
According as the number of high faces on a single is $r$, $d$, $d-1$
or at most $d-2$, omit
all marks, the marked low if present, priority winners on both lows,
or isolated marks on three fixed lows. Omit marked gates, restoring
one gate per doubly marked present cross. Lemma~\ref{exchange} excludes
contacts between omission candidates from the first two groups
and candidates from the first three, and between candidates from
the first three and gates. With $d$ highs only the low face is
eligible, so it has $d$ other highs. Priority, isolation and the matching
repair exclude the rest. Thus the expected book cost is at most
$B_A=D-2dp+(d-f)u$.

\paragraph{Cover B.}
Keep all book faces and use priority alone on zero, one, two or three
low choices in the same four groups. Lower bounds on expected savings per single are
\[
\begin{array}{c|cccc}
\text{high count}&r&d&d-1&\le d-2\\\hline
 A&rp&p&2M&L_0\\
 B&0&M&2M&3M
\end{array}
\]
If a variant with expected book cost at most $B_A$ saves at least $\alpha$ in every column and $B_A\ge r$, give that variant
weight $(r-b)/(B_A-b+\alpha)$ and the cheap book cover the rest.
The single and book coefficients coincide, so $s+a\le\nu$ gives
\[
 \tau\le\left(r-\frac{(r-b)\alpha}{B_A-b+\alpha}\right)\nu. \tag{1}
\]
Here and below a cover costing at most the mean exists.

For later use put $v=\max(0,p-L_0)/(2M)$ and give A and B weights
\[
 x=\frac{r-b}{B_A-b+v(D-b)+p+vM},\qquad y=vx. \tag{2}
\]
The remaining weight goes to cheap books. When $x+y\le1$ and
$rp\ge p+vM$, $2M(1+v)\ge p+vM$, each column saves at least
$x(p+vM)$, exactly the saving on books by substitution.

\section{Alternating signs and a balanced exchange}
The balanced exchange lets us consider a positive fraction of each
single's faces for omission. The cap still forces $p\le2/r$ whenever
there is an edge.

\begin{theorem}[Signs]
For $p=2^{1-d}$ and $B_A=D-2dp+(d-f)p^2$ we have
\[
 \tau\le(r-c_{r,f})\nu,\qquad c_{r,f}=\frac{(r-b)p}{B_A-b+p},
 \qquad 0<c_{r,0}<c_{r,1}.
\]
The factors for ranks four through six, in the same order, are
$184/47,120/31$, $411/83,1639/331$ and $9886/1653,950/159$.
\end{theorem}
\begin{proof}
We use the higher-order tournament of Reiher, R\"odl and Schacht
\cite[Section 1.3 and Fact 1.5]{rrs}, including its forbidden triple
of edges and marginal $2^{1-d}$.
Order the vertices and give independent fair signs to $(d-1)$-sets.
Mark a face if the signs obtained by deleting its points in order
alternate. Two patterns work. Number an edge from zero. For marked
deletions $i<j$ with initial signs $s_i,s_j$, the shared sign equals
$s_i(-1)^{j-1}=s_j(-1)^i$. Thus $(-1)^is_i$ and $(-1)^js_j$ are
opposite, impossible for three deletions.

Given the central signs, a neighbor has one fixed sign and one valid
completion. Its probability is $p$, independently across contacts
because fresh signs involve distinct tips. Thus $u=p^2$ and $2M\ge p$
since $dp\le3/4$. Also $3(1-p)^d\ge1$, directly for $d=3$ and by
$dp\le1/2$ thereafter. Use (1) with $\alpha=p$. Here $B_A>r$.
Increasing $f$ strictly decreases $B_A$, and decreasing $b$ only helps
since $B_A+p>r$.
\end{proof}

\begin{lemma}[Balanced exchange]
For $d\ge4$ put $k=\ceil{(d+2)/2}$. Protect a single face if $k$
other faces on its owner are high. At $d=4$ also protect it if two
others are high and a third other has degree four. No protected face
joins a gate or another protected face.
\end{lemma}
\begin{proof}
The gate case follows from Lemma~\ref{exchange}. In its two-owner
notation take $k$ witnessing lists per side. Each high list has at least
$d-1\ge k$ outside tips. At $d=4$ one list per side may have only two.
If selected, serve $Cx,Cy$ first, with different tips when both occur.
Next serve any remaining short list on each side, then the high lists,
using distinct tips within each side. A short list sees at most one
forbidden tip. The same intersection check as before allows processing
all $2k$ contacts after replacing both owners by $g$, gaining
$4k-w>0$.
\end{proof}

\section{A general bound and the five-set case}
The balanced exchange has two uses. It lets us ignore the exact
degree profile in large ranks and handle degree four separately at rank five.

\begin{lemma}[Transfer]\label{bridge}
If $d\ge4$ and $q\le4/d$, then
$\tau\le(r-dp/200)\nu$.
\end{lemma}
\begin{proof}
Keep all book faces. With probability half omit marked faces on
singles with more than $k$ highs. All are protected. Otherwise use
one priority order on all lows of the remaining singles.
There are at least $\floor{d/2}\ge2d/5$ choices on each such single,
each saving at least $p/5$. Thus either type saves at least $S=dp/25$
on average. Apply (1) with book cost $D$ and $\alpha=S$.
Here $r-b\ge r/4$ and $D-b+S\le2r$ since counting marks gives
$rp\le2$ on a nonempty host. The empty case is immediate.
\end{proof}

Assign independent uniform residues modulo $d^2$ to vertices.
Mark faces with distinct residues summing to an independent uniform
target. Equal deletion sums require equal deleted residues, and only
two deletions of that residue can leave distinct labels. The union
bound gives $p\ge(1-\binom d2/d^2)/d^2>1/(2d^2)$.
Replacement requires the deleted residue, so $q=1/d^2$.
This proves the explicit $1/(400d)$ saving of Theorem~\ref{main}.

\paragraph{The tournament rule.}
Orient every pair independently and fairly. Mark four points if an
odd number of their triples are cyclic. This is Baber's rule
\cite[p.~4 and Section 5]{baber}. A cyclic triangle has either a
source or sink outside it, or a mixed fourth vertex creating exactly
one further cyclic triangle. We need the rooted count as well.
For $n=4,5$ run through binary strings of length $\binom n2$
on lexicographically ordered pairs, with one meaning forward.
A sorted triple $i,j,k$ contributes one precisely when
$e_{ij}=e_{jk}\ne e_{ik}$. Sum modulo two on each four-set.
At $n=4$ each of the eight assignments to the fixed triangle
$(e_{12},e_{13},e_{23})$ in positions 1, 2 and 4 yields two successes
among eight completions.

At $n=5$ the counts for zero through five marks are
$(384,0,640,0,0,0)$. Thus $p=q=1/4$ with independent extensions
given the old arcs for distinct tips.

\paragraph{Proof at rank five.}
Repair gates as in A. With at least three highs, or two highs and a
degree-four low, omit all protected marks. At least two faces qualify
(use the other two lows in the latter case). Else omit every isolated
low mark. With two highs the three lows now have degree at most three.
Otherwise at least four lows have degree at most four. We save at least
\[
 \min\{2p,3p(3/4)^3,4p(3/4)^4\}=81/256.
\]
Using $B_A=9-8p+(4-f)p^2$ in (1) gives $5-162/(1169-16f)$.

\section{Four-sets and six labels}
Here the short lists are too short for the balanced exchange. We
choose tips on the weaker side first, and use a marking whose
extension probability never exceeds a third.

\paragraph{The split.}
We iterate the blow-up of the Frankl--F\"uredi design \cite{ff}.
For independent credit to Giraud for $2/7$ see \cite[p.~2]{pyz}.
We use the joint rate below and the weaker-side choice to price
an integral cover.
On $\mathbb Z/5$ and $\infty$ take as blocks the five triples
$\{\infty,i,i+1\}$ and the complements in $\mathbb Z/5$ of the five
diagonals $\{i,i+2\}$. Every pair belongs to two blocks.
Indeed a cycle edge leaves one diagonal and a diagonal leaves two.
Every four labels contain two blocks, by counting diagonals incident
to the missing point for finite labels. With infinity the three
finite points induce two cycle edges or one, in the latter case
forming a block themselves.

Give each vertex a string of $m$ independent uniform labels. At the
first nonconstant coordinate of a triple mark it if the three labels
form a block. Leave ties unmarked. Repeated labels on a split four-set
allow at most two distinct-label triples. If a constant triple occurs
there, only it can succeed later. Constant four-sets recurse.
Given a marked triple first splitting at coordinate $i+1$, consider
a replacement triple keeping a specified pair. The fresh tip must
match the prefix and then complete that pair. Its success
probability is $6^{-i}/3$, independently across tips. Thus as $m$ grows
\[
 p=\frac5{18}\sum_{i\ge0}36^{-i}=\frac27,\qquad
 u=\frac5{54}\sum_{i\ge0}216^{-i}=\frac4{43}.
\]
All inequalities follow at finite depth with truncated sums and
then by a limit, since the integer optimum is fixed.

\paragraph{Choosing on the weaker side.}
Use A with one change for at most one high. With no high try all four
by isolation. With one high and a low of degree at most two try all
three lows by isolation. The multipliers of the marginal are at least
$4(2/3)^3$ and $(2/3)^2+2(2/3)^3$, both above one.
With one high and three degree-three lows put all lows into the
priority order with the two-high group. Every priority choice saves
at least half the marginal by the conditional degree bound.

Such a new choice cannot join a gate. In the gate proof use another
degree-three face first, then the high face, avoiding the joining tip.
Against an omission with all three other faces high, take the weak side
$A'$ of Lemma~\ref{exchange} first. Choose outside on a degree-three
list, then distinctly on the high list. On $A$ serve $Cx$ avoiding
the $Cy$ tip if used, then one ordinary base distinctly. If stuck
on the last, both inside tips are available, so use $y$.
The same intersection check earns $10-9=1$, a contradiction.
Thus every single saves at least the marginal. Formula (1) with
$B_A=7-6p+(3-f)u$ gives the rank-four row of Theorem~\ref{main}.

\section{Bounded loads and the uniform saving of $1/100$}
We round the savings from $r$ down in units of $10^{-4}$.
The first two rows use parity (at rank seven both round to 212
from different values). The others use small random parts from Section~9.
Rows 9--12 illustrate this construction alone. The uniform result
below saves at least 100 units in each of those rows.

\[
\begin{array}{c|rr}
r&f=0&f=1\\\hline
6&356&460\\
7&212&212\\
8&107&129\\
9&89&89\\
10&65&76\\
11&57&57\\
12&43&49
\end{array}
\]
Use local rules with success $a(0)=a(1)=1$, $a(4)=1/4$ by the
tournament and $a(t)=2^{1-t}$ otherwise by signs. At size two the signs
test unequal bits. Each has the same conditional extension probability
as its marginal, given internal data.

\paragraph{Parity.}
Color vertices independently red with probability $z=3/4$ for $d=5$
or $1/2$ for $d=6$. Require an even red count $j$ and success on both
colors using independent rules per color and size. Parity forces one
deletion color, where the local cap applies (at most two deletions
are possible for local size zero or one).
The mass and list of replacement probabilities are
\[
 w_j=\binom dj z^j(1-z)^{d-j}a(j)a(d-j),\quad
 (q_i)=(\underbrace{za(j),\ldots}_{j},
 \underbrace{(1-z)a(d-j),\ldots}_{d-j}).
\]
A replacement must preserve color. Conditional on internal colors and
signs or arcs, distinct tips use independent fresh data even when
replacing the same slot.

Assign independent uniform priorities in $[0,1]$. At priority $t$
the probability of beating marked competitors has product form
$\prod_i(1-tq_i)^{n_i}$, with $n_i$ the number replacing slot $i$.
Pad to $d$ competitors to decrease the product. Given $j$ and success,
the colors are uniform over slots by constant local marginals.
Averaging over permutations gives at least $P_j(t)=\prod_i(1-tq_i)$
by the arithmetic-geometric mean inequality, since each exponent
averages to one. At $t=1$ use all contacts for isolation. Consequently
\[
 (p,u,M,L_0)=\sum_{j\ {\rm even}}w_j
 \left(1,\frac{\sum_i q_i}{d},\int_0^1 P_j(t)\,dt,3P_j(1)\right).
\]
For example $d=5$ gives $p=1801/16384$, $u=22897/1048576$.
Expanding the products and replacing $t^i$ by $1/(i+1)$ in the integral
gives (2) with its stated inequalities and the first two rows.

\paragraph{Proof of the uniform saving in Theorem~\ref{main}.}
The unrestricted rows for ranks four through eight (using Section~9 for rank eight) save at least
$107/10000$, with the smallest stated saving at rank eight.
Assume $d\ge8$. Write $\pi=\pi(H_3^{(d)})$ for the limiting maximum
density of a family of $d$-sets with at most two members on any
$d+1$ points. We first convert $d\pi$ into a saving.

Inject the host uniformly into $n$ points carrying an extremal family,
where $n$ is at least the host size and at least $d+1$. Mark preimages
of members. Averaging over subsets makes extremal densities
nonincreasing, so $p\ge\pi$. Conditional on a marked face in a fixed
$(d+1)$-set, permutations of that face make the other $d$ faces
exchangeable. At most one is marked, whence $q\le1/d$. This uses
symmetry on the complete host before restriction.

Keep all book faces as in Lemma~\ref{bridge}. With probability $1/6$
omit marked faces on singles with more than $k=\ceil{(d+2)/2}$ highs.
Otherwise use priority on all lows of the remaining singles.
The balanced exchange protects the first group, which saves $rp/6$ per single in expectation. In the second,
$M\ge p/2$, so the saving is at least
$(5/6)\floor{d/2}\,p/2\ge dp/6$.
Thus (1) applies with book cost $D$ and $\alpha=S=dp/6\le1/3$
since $rp\le2$. With $b=1+\floor{r/2}$ we have
\[
 \frac{r-b}{D-b+S}\ge\frac3{10}.
\]
Indeed at $S=1/3$ this reduces to $4r+2\ge7b$, true at 9 and 10
and gaining one unit of slack every two ranks. Hence we save at least
$dp/20$.

\paragraph{A finite density estimate.}
Here $k$ denotes the number of faces in the forbidden configuration,
independently of the exchange threshold above.
Take the smallest power of two $Q>d$, so $Q\ge16$ and
$x=d/Q\in[1/2,1)$. Set $N=2d^2$, independently of $n$ above.
In \cite[Theorem 3.1, (3.1)]{pyz} use rank $d$, field size $Q$,
$k=3$ and $h=1$. The binomial event requires zero successes.
Writing $(N)_d$ for the falling factorial gives
\[
\begin{aligned}
 d\pi &\ge \frac{(N)_d}{N^d}\prod_{i=2}^{d-1}(1-Q^{-i})
 (1-1/Q)^d\frac{d(Q-1)(Q^2+1)}{Q^4}(1-Q^{-3})^{N-d}\\
 &\ge \frac34\cdot\frac{239}{240}\cdot\frac{15}{16}\,
 x(15/16)^{16x}(1-x^2/8)=:g(x).
\end{aligned}
\]
Indeed the collision loss is at most $\binom d2/N<1/4$.
The product loses at most $\sum_{i\ge2}Q^{-i}=1/[Q(Q-1)]$.
Squaring $1-1/(2Q)$ gives more than $1-1/Q$, so $(1-1/Q)^Q$
increases under doubling. The rational factor equals
$x(1-1/Q)(1+Q^{-2})\ge15x/16$. The last loss is at most
$2d^2/Q^3\le x^2/8$. Finally
\[
 (\ln g)''=-1/x^2-2(8+x^2)/(8-x^2)^2<0.
\]
The endpoint values satisfy $g(1/2)>202/1000$ and $g(1)>218/1000$
by direct substitution. Concavity of $\ln g$ gives $d\pi>1/5$
throughout, so $dp/20>1/100$ as required.\hfill$\square$

\section{The first successful trial}
Yang and Zhu \cite[Section 2, Lemma 2.5]{yz} use two residues and
color each set by its first successful copy. Pikhurko, Yang and Zhu
\cite[Lemma 5.5 and Theorem 5.6]{pyz} allow failure and sum the first
successful indices in the second residue. We use this partial coloring
with a fixed number of independent trials for each part and size.
To apply it to integral covers we control the probability that adjacent
sets first succeed together. Since \cite[Theorem 1.1]{pyz} already gives
$d\pi(H_3^{(d)})\ge e^{-1}-o(1)$, the point of Theorem~9 is an
elementary construction with explicit finite parameters.

\begin{lemma}[Two sums]
Label vertices independently and uniformly modulo $h$. Allow at most
$L$ points per part of a face. For each part, each size $1\le t\le L$
and each trial $1,\ldots,K$, sample an independent local marking
of all $t$-sets on the full host with at most two marks per $(t+1)$-set.
Give each local set the index of its first success, failing if none,
and give the empty set index zero. Let $G$ be the probability of meeting
the load bound and succeeding everywhere, common to all faces when
local marginals are constant. Require also that the sum of vertex labels
modulo $h$ and the sum of part indices modulo $K$ hit independent
uniform global targets. Then $p=G/(hK)$ and the cap of two holds.
\end{lemma}
\begin{proof}
The targets give the probability. Three successful deletions would
delete in the same part by the first sum. All other indices agree,
so the affected indices coincide modulo $K$, hence are equal.
One trial then accepts three local deletions, impossible even when
the original load was $L+1$.
\end{proof}

\paragraph{Loads at most four.}
Use $L=4$, $h\ge d+1$ and the preceding local rules. A neighbor needs
its fresh label to match the deleted one. These necessary tests are
independent given old data. Thus $u=p/h$ is an upper bound,
$M\ge p/2$ and $L_0\ge3p(1-1/h)^d\ge3p/e>p$.
Use (1) with $\alpha=p$. For the table set $h=d+1$ and $K=1$ for
$d=7$, $K=2$ for $8\le d\le11$. Compute $G=R(h,d)/h^d$ from
$R(0,n)=[n=0]$ by choosing the vertices of the last part,
\[
 R(i,n)=\sum_{t=0}^{\min(4,n)}\binom nt
 [1-(1-a(t))^K]R(i-1,n-t).
\]

For every $d\ge3$ take $h=\ceil{d^{5/4}}$ and the least positive $K$
with $4^K\ge4d\,3^K$. Overload costs at most $\binom d5/h^4\le1/120$.
At most $d/2$ nonsingleton parts can fail, each with probability
at most $1/(4d)$. Thus $G\ge13/15$. Since $p\le1/r$, $B_A>r$ and
$B_A-b+p\le2r$, (1) saves at least $13/(120hK)$.
For $d\ge4$ Lemma~\ref{bridge} also saves $13d/(3000hK)$.

\section{Recursing on the loads}
The difficulty is to keep adjacent successes rare through every
level. We track the first trial at which either local set succeeds.

\begin{theorem}
Let $H_3^{(d)}$ consist of three $d$-edges on $d+1$ vertices.
For fixed $j\ge1$ and $\epsilon>0$ put
$W_j(d)=(\prod_{i=1}^{j-1}\ell_i(d))(\ell_j(d))^{1+\epsilon}$,
where $\ell_1(x)=\log_2 x$ and $\ell_{i+1}(x)=\log_2(\ell_i(x))$ for large $x$. Then
\[
 \pi(H_3^{(d)})=\Omega_{j,\epsilon}(1/(dW_j(d))),\qquad
 \tau\le(r-\Omega_{j,\epsilon}(1/W_j(d)))\nu.
\]
For $d>2048$ and $L=16\ceil{\log_2 d}$ one can take density
at least $1/(12dL^2)$ and saving at least $1/(2400L^2)$.
\end{theorem}
\begin{proof}
Construct marginal $p_d$ with joint at most $p_d a'_d$ for
$a'_d=\min(1,4/d)$. Mark singletons, use unequal bits at two and
the square modulus through 2048 for larger sizes. Above that put
$m=\ceil{\log_2 d}$, $h=\floor{d/m}$, $L=16m<d$,
$P=\min_{1\le t\le L}p_t$ and $K=\ceil{4m/P}$ in the two sums.
A load has mean at most $2m$. Counting $L$-subsets and bounding
failure by $e^{-KP}$ gives
\[
 G\ge1-d[(6/16)^{16m}+2^{-4m}]\ge7/8,\qquad
 p_d\ge P/(6d)
\]
since $K\le5m/P$. Adjacent successes require matching labels.
Given this match the affected size is $T=1+\mathrm{Bin}(d-1,1/h)$.
At size $t$ with local joint $u_t$, equal first indices have probability
at most $\sum_{i\ge0}(1-2p_t+u_t)^i u_t\le a'_t/(2-a'_t)$.
Ignore other tests except the targets, using zero success above $L$.
The joint divided by $p_d$ is at most
$\E[a'_T/(2-a'_T)]/(hG)$.
For $t\ge6$ the integrand is at most $(4/t)(3/4)$, otherwise at most
$4/t$. With $X\sim\mathrm{Bin}(d,1/h)$ we have
$\Pr(T=t)/(ht)=\Pr(X=t)/d$.
Its mean $\mu=d/h\ge12$ gives $\Pr(X\le5)\le\mu/(\mu-5)^2\le1/2$.
Hence the ratio is at most $4(3/4+1/8)/(dG)\le4/d$.

A single level with square modulus for all local sizes above two
gives $P\ge1/(2L^2)$. Even without the balanced exchange, averaging covers A and B saves
at least $M/2$ on every single at book cost at most $D$.
Thus (1) saves $M/16\ge p_d/80$, giving $1/(960dL^2)$ at one level
and the density order of saving at every fixed depth.
For full recursion induct on
$p_d\ge c/[d(1+\log_2 d)^{1+\epsilon}]$ using
$6L(1+\log_2 L)^{1+\epsilon}\le(1+\log_2 d)^{1+\epsilon}$
eventually and choosing $c>0$ for the finite prefix.
Each further application of $P/(6d)$ shifts logs by one up to constants,
since denominators eventually increase and the prefix has positive minimum.
Apply Lemma~\ref{bridge}. On complete hosts the marked family avoids
$H_3^{(d)}$ with expected density $p_d$, so the limiting maximum
density (which exists by averaging over subsets) is at least $p_d$.
\end{proof}

\section{Limits of the method}
The following bounds concern specific ways of pricing marks. They
place no upper bound on what other exchange arguments might save.

\paragraph{Independent trials.}
Allow arbitrary independent identically distributed labels on $h$
parts and any load cutoffs. Take independent uniform targets independent
of all other data. Conditional on the partition, assume independence
across parts and between trials within each part. For every specified
part and local $t$-set with $t\ge t_0$, assume each of at most $K$
trials succeeds conditional on that partition with
probability at most $C/(t g(t))$, where $C\ge1$, $1\le g(x)\le x$,
$g$ is nondecreasing and $g(x)/x$ nonincreasing. For $h\ge\sqrt d$,
writing $m=\ln d$, we claim
\[
 p=O(1/(d m g(m))).
\]
For $g(x)=x$ this holds also for smaller $h$, since a load reaches
$\lambda=d/h$ and $p\le CK/(\lambda^2 hK)$.
Uniform injective checksum trials with any modulus $N$ meet this
quadratic hypothesis by the birthday bound
$e^{-t(t-1)/(2N)}/N=O(t^{-2})$.

Raise $t_0$ to make the bound at most half.
As the targets alone give $p\le1/(hK)$, it suffices to treat $K<\lambda m g(m)/(65536C)$, so
$\lambda m^2\ge1$. If a mean load $\mu_i>\lambda m^3$, that part
succeeds with probability at most $e^{-\mu_i/8}+2CK/\mu_i$ by the
binomial lower tail and a union bound. Dividing by $hK$ suffices
since $\lambda m^2 e^{-\lambda m^3/8}\le1$ eventually.
Otherwise at least $h/(2m^3)$ parts have mean at least $\lambda/2$,
as these carry at least half the mass.

Replace loads by independent Poisson variables with the same means.
For each such part use threshold
\[
 T=\begin{cases}
 \max(t_0,\ceil{\sqrt{\lambda m}/64})&\lambda\le m,\\
 \ceil{\lambda/8}&\lambda>m.
 \end{cases}
\]
Then $Tg(T)\ge\lambda g(m)/4096$ by the two monotonicities.
The probability of reaching $T$ is at least $e^{-m/8}$ eventually.
For $\lambda>m$ use Chebyshev. Otherwise thin to mean
$a=\min(T,\lambda/2)$ and take mass at $T$, at least $(a/(eT))^T$.
If $a=T$, use $T\le m/8$. Else the negative log is at most
$T\ln(2eT/\lambda)$, which is $O(\ln m)$ for $T=t_0$ and otherwise
at most $2eT^2/\lambda\le m/8$.
Above threshold failure has probability at least
$\exp(-2CK/(Tg(T)))\ge e^{-m/8}$.
Thus the product of conditional success bounds averages to at most
$\exp(-h d^{-1/4}/(2m^3))$. Conditioning on total $d$ restores
multinomial loads at cost $O(\sqrt d)$ by Stirling's formula.
This proves the claim even for rules depending on identities, since
the conditional bounds depend only on loads.

\section{Local obstructions}
We finish the analysis by locating the constraint that the rank-five
exchange removes, then illustrate why several simpler changes fail.

\paragraph{The four-high constraint.}
At rank five retain cheap books at cost three. For every other rule
credit at most $p$ on the four-high row and charge at least
$9-8p+(4-f)u$ per book. Require the cap on all five-sets of arbitrarily
large hosts and uniform adjacent joint bound $u$.
On $n$ vertices write $j$ for the mean adjacent joint. The count of
marked extensions of a random triple has mean $(n-3)p$ and second
factorial moment $(n-3)(n-4)j$. Nonnegative variance gives
$j\ge p^2-p(1-p)/(n-4)$. The number of marks on a random five-set
has mean $5p$ and second factorial moment $20j\le5p$.
Thus in the limit $p\le1/4$ and $u\ge p^2$, also for mixtures by
convexity. Isolated vertices can be added to test uniform coefficients.
At total weight $x$ on other rules even ignoring all remaining rows
the saving is at most
\[
 \min\{xp,2-x[6-8p+(4-f)p^2]\}
 \le\frac{2p}{6-7p+(4-f)p^2}\le\frac8{72-f}.
\]
Balance the two terms and use $6-(4-f)p^2>0$ for monotonicity.
The extra degree-four protection allows credit above $p$.

\paragraph{Gates and books.}
On pages $0123,0124$ with cross $0134$, both $013,014$ can be blocks
(use labels $\infty,0,1,4$ on $0,1,3,4$). Omitting both loses the
cross. Mixing unrelated marks on one edge also risks three deletions,
for example two infinity blocks on $\infty,0,1,2$ and a cyclic
orientation on $012$. With three pages on $012$ and tips $3,4,5$,
each triple hits at most two of the nine crosses, so buying the
spine and covering all crosses costs at least six.

\paragraph{Lists alone.}
For singles $0123,0146,0157,0689,078a$ fix contacts $0124,0135$.
Give $016,017$ the respective tip lists $2358,2348$.
Each listed extension is a contact, but only tip 8 avoids both fixed
edges on either list, and both survivors contain $018$.

For a larger example add a common apex to triples $(i,j,i+j)$ in
three cyclically ordered parts indexed modulo 11. Add contacts by
coning each within-part pair with each point of the next part.
The three high faces per single give 33 disjoint contact cliques of
order 11 (fix consecutive parts and the next point). Hence at most
33 of these faces can be omitted independently. If only unused faces
may be bought, exactly 165 are needed to cover these contacts. Buy the cones
on all within-part pairs. Conversely choose the next point at the
pair midpoint. Either the pair or an endpoint and midpoint determine
the contact, so these 165 share no face. The 121 singles form an
inclusion-maximal packing since every added edge contains two owned
faces. The 165 midpoint contacts beat them in cardinality and score.
Neither example refutes a claim requiring optimality.

\section{Verification scope}
The proofs above use finite random choices, averaging and asymptotic
estimates. The Lean~4 formalization, exact-arithmetic checks and replay
instructions are publicly available in the
\texttt{hypergraph-\allowbreak face-\allowbreak covers} directory of
\texttt{github.com/\allowbreak Tchotchke/\allowbreak math-\allowbreak companions}.
The companion provides two different checks. We list the graph
statements so that their hypotheses and scope can be compared directly
with the paper.

\paragraph{Machine-checked in Lean 4.37.1.}
The following are graph-level results in the namespace \texttt{AZ}.
The clique-free conclusions require the stated exclusion.
\begin{itemize}
\item \texttt{AZ.universal\_sub\_r} proves the alternating-sign bound
in integer form. The six corollaries are \texttt{AZ.signs4},
\texttt{AZ.signs5}, \texttt{AZ.signs6} and their
\texttt{\_clique\_free} versions.
\item \texttt{AZ.rank4\_general} and \texttt{AZ.rank4\_clique\_free}
give $1673/429$ and $4352/1131$.
\item \texttt{AZ.rank5\_general} and \texttt{AZ.rank5\_clique\_free}
give $5683/1169$ and $5603/1153$.
\item For $d\ge4$, \texttt{AZ.balanced\_exchange\_bridge} proves
Lemma~\ref{bridge} for a finite uniform sample with cap two, marginal
at least $x/y$ with $y>0$ and adjacent joint at most $4/d$ times the first marginal.
The square modulus construction in \texttt{AZ.mod\_square} gives
$400d\,\tau\le(400d(d+1)-1)\nu$ without a marking assumption.
\end{itemize}

\paragraph{Mathematical proofs with exact Python checks.}
The bounded-load bound and its transfer improvement, the single-level
and iterated-log bounds for covers and Tur\'an density, the improvements
at ranks six through twelve, the $1/100$ deduction from \cite[(3.1)]{pyz}, the barriers and local obstructions, and
the separate rational comparison $0<c_{r,0}<c_{r,1}$ are outside the
Lean formalization. The script \texttt{verify.sh} checks finite
calculations, examples and negative controls using integers and exact
fractions. These computations do not certify asymptotic arguments or
universal quantifiers. The manuscript checker tests selected numerical
substitutions against the printed formulas. Exact string checks can reject equivalent
typesetting. The cited density theorem is an external input.

\end{document}